\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks,pdfstartview={}]{hyperref}
\usepackage{url}
\usepackage{graphicx}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{thma}{Theorem A}
\newtheorem*{thmb}{Theorem B}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\R}{\mathbb{R}}

\title[The symmetric start of the Aaronson--Keane walk]{The symmetric start of the Aaronson--Keane walk: a continued-fraction rule}
\author{Joshua Boorstein}
\email{josh.boorstein@outlook.com}
\urladdr{https://orcid.org/0009-0007-1291-2321}

\begin{document}

\begin{abstract}
The deterministic random walk of Aaronson and Keane steps $+1$ or $-1$ according as the orbit of a rotation by $\theta$ lies in
one half of the circle or the other; its first returns to $0$ cut the starting points into cells. Boshernitzan and Ralston
decided by continued-fraction digits when one distinguished start never returns, and Ralston showed that at irrational $\theta$
exactly one point starts a walk that stays positive. We ask the same question for the symmetric start $u_0 = \frac12 + \frac\theta2$, whose orbit is
mirror-symmetric about $\frac12$. For irrational $\theta$ its walk never returns exactly when $1/\theta = [a_1; a_2, \dots]$ has
$a_1$ odd and $a_2, a_3, \dots$ even; this extends examples of Ralston and of Chen and Rasmussen. For rational $\theta$ the question
changes: when the denominator is even every start returns; when it is odd the symmetric start meets a cut, and the
non-returning starts form one interval. In the coordinate $v = 2(1 - u_0)$ the symmetric start is the point $v = 1 - \theta$, and
it is an end point of this interval exactly when $1/\theta = [a_1; a_2, \dots, a_n]$ has
$a_1$ odd and $a_2, \dots, a_n$ even, the interval lying above or below it (in $v$) according to the parity of $n$; at every other rational
$\theta$ it lies inside a cell. On this class we list all the cells: they come in one block of $\lfloor a_i/2\rfloor$ equal cells
for each digit, stacked alternately from the two ends of the circle of starts toward the interval, and their return times are the
denominators of the intermediate fractions of $\theta$ with even denominator. The numbers of cells on the two sides of the
interval are $M - 1$ and $1 - m$, where $M$ and $m$ are the maximum and the minimum over a period of the walk started just above
$\frac12$. The proofs run
Ralston's renormalization at every $\theta$, rational included; along the way we show that for the walk of one arc against another over any
rotation, reversing an excursion exchanges its visits to the two arcs, so that its word is antipalindromic.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}
Let $\theta \in \R$ and let the rotation $u \mapsto u + \theta$ act on $\R/\Z$. The walk of Aaronson and Keane \cite{AK} adds $-1$
when the orbit is in $(0, \frac12]$ and $+1$ when it is in $(\frac12, 1]$; started in $(\frac12, 1]$ it first returns to $0$ after
$\tau \ge 2$ steps, or never. On the starting points this defines a partition $A(\theta)$: the maximal intervals on which the
return time and the word of steps are constant, its \emph{cells}, and the set of starts that never return (Section~\ref{sec:walk}).
For irrational $\theta$ the walk is recurrent \cite{AK}, and its visits to $0$ are well studied \cite{ADDS15}.

The walk is also the error term in Weyl's equidistribution theorem: $S_n(u_0) = 2\bigl(\#\{i < n : u_i \in (\frac12, 1]\} -
\frac n2\bigr)$ is twice the local discrepancy of the orbit for a half-circle. For irrational $\theta$ it is $o(n)$, by unique
ergodicity, and unbounded, by Kesten's theorem \cite{Kes66}, and how it oscillates between these bounds is governed by the
continued fraction of $\theta$ \cite{Ral}. Dolgopyat and Sarig \cite{DS26} survey the ways in which this error term can be
biased; the first is a sign bias, an error term that never changes sign. Starts at which it never becomes negative exist by a
lemma of Peres \cite{Per88} and form a null set \cite{Hal76}, and a start whose walk never returns is one at which it stays
positive.

Which starts never return? In Ralston's normalization the walk starts at $x = u_0 - \frac12$, and a start that never returns
is a point of the \emph{strictly heavy set}. Boshernitzan and Ralston \cite{BR09} decide by the parities
of the continued-fraction digits of $\theta$ when the walk from $x = 0$ never returns (see also \cite[Prop.~4.3]{Ral}), and at irrational $\theta$ the strictly heavy set is a
single point \cite[Thm.~1]{Ral14}, which is $x = 0$ exactly when all digits of odd index are even \cite[Cor.~1.0.1]{Ral14}. Here we
ask the same question for another start, the \emph{symmetric start} $u_0 = \frac12 + \frac\theta2$, i.e.\ $x = \frac\theta2$. Its
two-sided orbit $u_i = \frac12 + (2i + 1)\frac\theta2$ is mirror-symmetric about $\frac12$, $u_i + u_{-1-i} = 1$, so its word read
backwards is its word with the signs reversed. In the coordinate $v = 2(1 - u_0)$ of the starts it is the point $v = 1 - \theta$,
the edge of the \emph{window} $W(\theta) := [0, 1 - \theta]$. Call a set \emph{good} if it is a union of cells, up to end points.
At irrational $\theta$ the symmetric orbit meets no cut, and Theorem~B answers the question as asked; so it does at rational
$\theta = p/q$ with $q$ even, where it meets no cut either and returns, as every walk does (Lemma~\ref{lem:akpar}). With $q$ odd
it meets one, $u_i \in \{\frac12, 1\}$ for $2i + 1 = q$; there the non-returning starts form a single atom
(Lemma~\ref{lem:akpar}), the rational form of the strictly heavy set, and the question becomes where the symmetric point lies
relative to it. Theorem~A answers this, and counts the cells on each side of the symmetric point.

\begin{thma}
Let $\theta \in (0, 1)$ be rational and $1/\theta = [a_1; a_2, \dots, a_n]$, with last digit at least $2$. The point $1 - \theta$
lies inside no cell of $A(\theta)$ if and only if $a_1$ is odd and $a_2, \dots, a_n$ are even. In that case the denominator of
$\theta$ is odd, the non-returning set is a single interval with $1 - \theta$ as an end point, lying above $1 - \theta$ if $n$ is
odd and below it if $n$ is even; so $W(\theta)$ is good exactly when $n$ is odd, and its complement exactly when $n$ is even.
Then $\frac12(a_1 - 1) + \frac12(a_3 + a_5 + \cdots)$ cells lie below $1 - \theta$ and $\frac12(a_2 + a_4 + \cdots)$ above it,
the sums running over the digits present.
\end{thma}

\begin{thmb}
Let $\theta \in (0, 1)$ be irrational and $1/\theta = [a_1; a_2, \dots]$. The walk from the symmetric start never returns if and only if
$a_1$ is odd and $a_2, a_3, \dots$ are all even; equivalently, the symmetric start lies in no cell of $A(\theta)$. It is then
the only start meeting no cut whose walk never returns \textup{(}Ralston \cite[Thm.~1]{Ral14}\textup{)}.
\end{thmb}

Theorem~A is Theorem~\ref{thm:window} with Proposition~\ref{rem:maxmin}, and Theorem~B is Theorem~\ref{thm:windowirr}. Theorem~B has been seen at one $\theta$ and along one family:
\cite[Ex.~7.0.2]{Ral14} finds the strictly heavy point $\frac\theta2$ at $\theta = \frac{\sqrt2}2 = 1/[1; 2, 2, \dots]$, and
\cite[Ex.~2.10]{CR25} sketches that the walk from the symmetric start never crosses $0$ along $1/\theta = [2m + 1; 2m + 2,
2m + 2, \dots]$, $m \ge 2$, using the same symmetry of its orbit. The digit class of Theorem~B, with size bounds, is also the hypothesis of
\cite[Thm.~1.1]{CR25}, which concludes that the orbit of $(\frac12, s)$ under the skew product $(u, s) \mapsto (u + \theta, s +
f(u))$ is dense, a statement about another point. The uniqueness clause of Theorem~B is \cite[Thm.~1]{Ral14}, which we reprove in
our setting. In the indexing of Theorem~B, which is Ralston's, the two criteria read
\[ x = 0: \ a_1, a_3, a_5, \dots \text{ even}; \qquad x = \tfrac\theta2: \ a_1 \text{ odd}, \ a_2, a_3, a_4, \dots \text{ even}. \]

Both theorems are proved by one test. Ralston's renormalization \cite[\S3]{Ral} is a chain of three rules, (P), (D), (R2)
(Lemma~\ref{lem:ralston}); they carry windows to windows (Lemma~\ref{lem:window}) and the edge to the edge, and the digit $a_i$
decides at each stage whether the edge falls inside the first cell. The same chain lists the cells on the class
(Proposition~\ref{prop:cells}): they fill $[0, 1]$ from both ends in blocks, one block of $\lfloor a_i/2\rfloor$ equal cells per digit,
and their return times are the denominators of the intermediate fractions of $\theta$ with even denominator; the two counts of
Theorem~A are also $M - 1$ and $1 - m$, where $M$ and $m$ are the maximum and the minimum of the walk from $x = 0$ over a
period (Proposition~\ref{rem:maxmin}). Proposition~\ref{rem:ecf} restates the conditions for a good $W(\theta)$ and a good $W^c(\theta)$, and the class of
Theorem~B, in the even
continued fraction of $|1 - 2\theta|$, the coordinate in which Ralston's chain is the even Gauss map and in which Dolgopyat and
Sarig organize the walk \cite{DS26}.

Along the way we prove three general facts. Ralston's rules are stated in \cite[\S3]{Ral} for irrational $\theta$; we prove them at every
$\theta$ (Lemma~\ref{lem:ralston}), the rotation step being the arc removal of \cite[Thm.~26]{Hoo13}. For $\theta = p/q$ every cell
is a union of an even number of atoms $[k/q, (k + 1)/q]$, and the non-returning set is one atom or empty as $q$ is odd or even
(Lemma~\ref{lem:akpar}). The map $v \mapsto 2u_{\tau - 1}$, read off the last point of the excursion, reflects each cell in its centre, the start whose
excursion is mirror-symmetric, a finite counterpart of the symmetric start in every cell (Corollary~\ref{cor:cellrefl}).
We prove it from an antipalindrome lemma for the walk of any arc against any other arc over any rotation: reversing an
excursion exchanges its visits to the two arcs (Lemma~\ref{lem:akreflect}). The lemma is stated for any two arcs because its
proof needs them, the renormalized arcs overlapping; the corollary alone can also be read off the chain (end of
Section~\ref{sec:refl}).

\emph{Motivation.} Besides the heavy-set question, the partition $A(\theta)$ arises in the limit of perpendicular billiard beams in
thin right triangles, studied in a series in preparation \cite{TG} that uses the results here; no result of that series is used
here.

\subsection*{Organisation}
Section~\ref{sec:walk} sets up the walk and proves Ralston's rules at every $\theta$. Section~\ref{sec:parity} proves the parity
lemma, Section~\ref{sec:windows} the window test, at rational and irrational $\theta$, and its even-continued-fraction form,
Section~\ref{sec:cells} the counts, the extremes of the walk and the list of the cells on the class, and Section~\ref{sec:refl}
the antipalindrome lemma and the cell reflection. No proof depends on a computation.

\section{The walk and Ralston's rules}\label{sec:walk}
For $\theta \in \R$ let the rotation $u \mapsto u + \theta$ act on $\R/\Z$, whose points we represent in $(0, 1]$, and put
$f(u) := -1$ for $u \in (0, \frac12]$, $f(u) := +1$ for $u \in (\frac12, 1]$. For a \emph{start} $u_0 \in (\frac12, 1]$ put
$u_i := u_0 + i\theta \pmod 1$, $S_n(u_0) := \sum_{i < n} f(u_i)$, and let $\tau = \tau_\theta(u_0) \in \{2, 3, \dots, \infty\}$ be
the first $n \ge 1$ with $S_n(u_0) = 0$ (note $S_1 = 1$). This is the deterministic random walk of Aaronson and Keane
\cite{AK}; for its modern theory see \cite{ADDS15}, for its renormalization by first returns to intervals symmetric about
$\frac12$ \cite{CR25}, and for its organization by the even continued fraction of $|1 - 2\theta|$ \cite{DS26}. On the starts we use the coordinate $v := 2(1 - u_0) \in [0, 1)$,
which reverses orientation: $v = 0$ is $u_0 = 1$, the symmetric start $u_0 = \frac12 + \frac\theta2$ is $v = 1 - \theta$, and
Ralston's $x = u_0 - \frac12$ is $(1 - v)/2$; \emph{above} and \emph{below} always refer to $v$. A \emph{cell} is a maximal open interval of
starts on which $\tau < \infty$ and $u_i \notin \{\frac12, 1\}$ for $0 < i < \tau$; on a cell the return time $\tau$ and the
word $(f(u_i))_{i < \tau}$ are constant. Write $A(\theta)$ for the partition of $[0, 1)$, in $v$, into the cells and the
\emph{non-returning set} $\{\tau = \infty\}$, up to the countable set of starts that meet a cut. It depends only on
$\theta \bmod 1$.

\begin{lemma}[Ralston]\label{lem:ralston}
\begin{enumerate}
\item[(P)] $A(\theta + 1) = A(\theta)$.
\item[(D)] $A(1 - \theta)$ is the image of $A(\theta)$ under $v \mapsto 1 - v$.
\item[(R2)] Let $0 < \theta < \frac12$ and $\theta' := \theta/(1 - 2\theta)$. Then $(0, 2\theta)$ is a cell of $A(\theta)$, with
$\tau = 2$ \textup{(}the \emph{rung}\textup{)}, and the affine map $v \mapsto v' := (v - 2\theta)/(1 - 2\theta)$ carries the
restriction of $A(\theta)$ to $[2\theta, 1)$ onto $A(\theta')$, cells onto cells and the non-returning set onto the
non-returning set.
\end{enumerate}
\end{lemma}

\begin{proof}
(P) is clear, since only $\theta \bmod 1$ enters. (D): the flip $\jmath(u) := \frac32 - u$ conjugates $u \mapsto u + \theta$
to $u \mapsto u - \theta$, preserves $f$ off $\{\frac12, 1\}$, and maps $(\frac12, 1]$ onto $[\frac12, 1)$; so the walks
from $u_0$ at $\theta$ and from $\jmath(u_0)$ at $1 - \theta$ have the same increments, and the same return times, off a
countable set. In $v$ the map $\jmath$ is $v \mapsto 1 - v$.

(R2). The rung: a start $u_0 \in (1 - \theta, 1]$, i.e.\ $v < 2\theta$, has $u_1 = u_0 + \theta - 1 \in (0, \theta]$, so
$S_2 = 0$. For the rest, remove the arcs $I_- := (\frac12 - \theta, \frac12]$ and $I_+ := (1 - \theta, 1]$ and collapse
them. \emph{Arc removal:} if $I = (a - \theta, a]$ is an arc of length exactly $\theta$, the first return of the rotation by
$\theta$ to the complement of $I$ is the rotation by $\theta$ on the circle of length $1 - \theta$ obtained by collapsing
$I$ to a point. Indeed, for $u \notin I$ either $(u, u + \theta]$ misses $I$, or $u + \theta \in I$ and $(u, u + 2\theta]
\supseteq I$; the collapsed displacement is $\theta$ either way. Applied to $I_-$ and then to $I_+$ (still an arc of length
$\theta$ ending at a point), the first return to $C := (0, \frac12 - \theta] \cup (\frac12, 1 - \theta]$ is the rotation by
$\theta$ on a circle of length $1 - 2\theta$, i.e.\ the rotation by $\theta'$ after normalizing the length to $1$ (this
covers $\theta > \frac14$, where a return can pass $I_-$ and then $I_+$), and $f$ restricted to $C$ is $-1$ and $+1$ on its
two halves. So the walk counted on the visits to $C$ is the walk at $\theta'$, read through the collapse $\pi$, which fixes
$(0, \frac12 - \theta]$ and translates $(\frac12, 1 - \theta]$ by $-\theta$; on the starts this is $v \mapsto v'$. Call it
the collapsed walk, $S'$.

Let $u_0 \in (\frac12, 1 - \theta]$. Then $S_n = S'_n + \Delta_n$, where $S'_n$ is the collapsed walk counted on the visits to $C$
before time $n$ and $\Delta_n$ is the number of visits to $I_+$ minus the number of visits to $I_-$ before time $n$; and $\Delta_n =
\mathbf 1[u_n \in (0, \frac12]]$, because the orbit passes from $(\frac12, 1]$ to $(0, \frac12]$ only from $I_+$ and back
only from $I_-$, and $I_+$, $I_-$ always lead across.
The collapsed walk returns to $0$ by a step $-1$ at a point $u \in (0, \frac12 - \theta]$ of $C$. The next point $u +
\theta$ lies in $(0, \frac12]$, so at that moment $S = 0 + 1$. If $u + \theta \in I_-$, the next step is $-1$ and $\Delta$ drops
to $0$; if $u + \theta \in (\theta, \frac12 - \theta]$, it is a visit to $C$ with step $-1$. Either way $S = 0$ one step
later: the original walk returns exactly one step after the collapsed one, and not earlier, since before that $S' \ge 1$,
or $S' = 0$ and $\Delta = 1$. In particular $\tau = \infty$ if and only if the collapsed walk never returns. The itineraries
correspond: the arcs end at the cuts $\frac12$ and $1$, so an original cut $u_i \in \{\frac12, 1\}$, $1 \le i < \tau$, has
$u_{i-1} \in \{\frac12 - \theta, 1 - \theta\}$, a visit to $C$ at a cut of the collapsed walk, and conversely.
\end{proof}

The arc removal is, for the rotation and its coding, the step of \cite[Thm.~26]{Hoo13}, used there for polygon exchanges
(Hooper removes a different pair of arcs); we give the argument because the return times of the walk are what we need.
Figure~\ref{fig:collapse} shows the arc removal.

\begin{figure}[ht]
\centering
\includegraphics[width=0.82\textwidth]{fig_collapse.pdf}
\caption{The arc removal in the proof of Lemma~\ref{lem:ralston}(R2), at $\theta = \frac5{17}$. Left: the circle coloured by $f$,
$-1$ (orange) and $+1$ (blue), with the arcs $I_-$ and $I_+$ hatched; an orbit that lands in $I_+$ (dots and arrows) is carried past
it at the next step. Right: collapsing them to points leaves the rotation
by $\theta$ on a circle of length $1 - 2\theta$, with $f = -1$ and $+1$ on its two halves; normalized, it is the rotation by
$\theta' = \theta/(1 - 2\theta)$.}
\label{fig:collapse}
\end{figure}

Iterating the three rules (reduce by (P), flip by (D) when $\theta > \frac12$, emit the rung, continue at $\theta'$) is
Ralston's renormalization of the walk \cite[\S3]{Ral}; we call the sequence of rotation numbers $\theta^{(0)} := \theta, \theta^{(1)}, \dots$ it produces
the \emph{chain} of $\theta$.

\section{Parity}\label{sec:parity}
For $\theta = p/q \in [0, 1)$ in lowest terms ($q \ge 1$) call the intervals $[k/q, (k + 1)/q]$, $0 \le k < q$, in the
coordinate $v$, the \emph{atoms} of $A(\theta)$. The cut points of $A(\theta)$ are the $v$ with $u_i \in \{\frac12, 1\}$ for
some $i$, and these lie in $\{0, 1\} + (2/q)\Z \subset (1/q)\Z$; so every cell, and the non-returning set, is a union of atoms.

\begin{lemma}\label{lem:akpar}
Let $\theta = p/q \in [0, 1)$ in lowest terms. Every cell of $A(\theta)$ is a union of an even number of atoms. The
non-returning set is non-empty if and only if $q$ is odd, and then it is a single atom; for $0 < \theta < \frac12$ this atom
lies in $[1 - 2\theta, 1]$. Consequently the cells below the non-returning atom end at even multiples of $1/q$, and those above
it at odd multiples.
\end{lemma}
For irrational $\theta$ compare \cite[Thm.~1]{Ral14}: there the starts from which the walk stays on one side forever form a
single point.

\begin{proof}
Induction on the chain of $\theta$ (Lemma~\ref{lem:ralston}). (R2), $\theta < \frac12$: the rung $(0, 2\theta)$ consists of $2p$
atoms. The remainder is $A(\{p/(q - 2p)\})$ scaled by $(q - 2p)/q$, so its atom is again $1/q$; the new denominator $q - 2p$
has the parity of $q$ and is prime to $p$, and (P) does not change it. (D): $1 - \theta = (q - p)/q$ has the same $q$. Since
$q$ drops at every (R2) step, the chain ends at $\theta = \frac12$ ($q = 2$: one cell, of $2$ atoms) or at $\theta = 0$ ($q =
1$: no cell, the non-returning set is the one atom), according to the parity of $q$.

Location: while $\theta^{(k)} < \frac12$ the rungs keep the absolute width $2\theta$, since with $Y := 1/\theta$ the scale after $k$
steps is $\prod_{i < k}(1 - 2\theta^{(i)}) = (Y - 2k)/Y$ and $\theta^{(k)} = 1/(Y - 2k)$. With $k_*$ the first index with $Y - 2k_* \le 2$,
the last remainder starts at $2k_*\theta \ge 1 - 2\theta$. In particular every cell below $1 - 2\theta$ is a rung of width
$2\theta$. The last statement follows by counting atoms from $0$ upwards and from $1$ downwards.
\end{proof}

For odd $q$ the measure of the non-returning set can also be read off the cycle lemma \cite{DM47, DZ90}: along an orbit the $q$
steps of a period sum to $+1$ or to $-1$, according to the position of the orbit; when they sum to $-1$ every walk returns, and
when they sum to $+1$ exactly one of the $q$ cyclic shifts has all its partial sums positive, which is the one start of that
orbit whose walk never returns. The orbits with period sum $+1$ make up half of the orbits, by measure, so the
non-returning set has measure $1/(2q)$ in $u$, one atom in $v$. For even $q$ the sum is $0$, and every walk returns within one period.

\section{Windows and the window test}\label{sec:windows}
For $\theta \in \R$ put $W(\theta) := \{v \in [0, 1) : v \le 1 - \theta\}$ (empty if $\theta > 1$) and $W^c(\theta) := [0, 1)
\setminus W(\theta)$.

\begin{lemma}\label{lem:window}
Off countable sets:
\begin{enumerate}
\item[(R2)] Let $0 < \theta < \frac12$, $\theta' = \theta/(1 - 2\theta)$ \textup{(}not reduced\textup{)}. The map $v \mapsto
v'$ of Lemma~\ref{lem:ralston} carries $W(\theta) \cap [2\theta, 1)$ onto $W(\theta')$ and $W^c(\theta) \cap [2\theta, 1)$
onto $W^c(\theta')$. If $\theta \le \frac13$ the rung lies in $W(\theta)$; if $\theta \ge \frac13$, then $\theta' \ge 1$ and
$W(\theta') = \emptyset$ \textup{(}up to a point\textup{)}.
\item[(D)] The map $v \mapsto 1 - v$ carries $W(\theta)$ onto $W^c(1 - \theta)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(R2). The map $v \mapsto (v - 2\theta)/(1 - 2\theta)$ sends $1 - \theta$ to $(1 - 3\theta)/(1 - 2\theta) = 1 - \theta'$, and is
increasing; this gives the windows. The rung $(0, 2\theta)$ lies in $W(\theta)$ if and only if $2\theta \le 1 - \theta$, and
$\theta' \ge 1$ if and only if $\theta \ge \frac13$. (D). With $\jmath(u) = \frac32 - u$ and $\tilde\theta := 1 - \theta$:
$W(\theta) = \{u_0 \ge \frac12 + \frac\theta2\}$ is mapped onto $\{\frac12 < u_0 \le \frac12 + \frac{\tilde\theta}2\} =
W^c(\tilde\theta)$, up to an end point.
\end{proof}

So each map of the chain sends a window, minus the rungs it emits, onto a window of the next level, $W$ onto $W$ under (R2)
and $W$ onto $W^c$ under (D), and the normalized coordinate of what remains is carried along, reversed by a flip.

\subsection*{The window test}
Recall that a subset of $[0, 1)$ is good for $A(\theta)$ if it is a union of cells of $A(\theta)$, up to end points. For a window
this asks two things: that its edge $1 - \theta$ be an interior point of no cell (cells are open intervals), and that it meet
the non-returning set in at most an end point.

\begin{theorem}\label{thm:window}
Let $\theta \in (0, 1)$ be rational and $1/\theta = [a_1; a_2, \dots, a_n]$, in the expansion whose last digit is at least $2$.
\begin{enumerate}
\item $W(\theta)$ is good if and only if $a_1$ is odd, $a_2, \dots, a_n$ are even, and $n$ is odd.
\item $W^c(\theta)$ is good if and only if $a_1$ is odd, $a_2, \dots, a_n$ are even, and $n$ is even.
\item The edge $1 - \theta$ is an interior point of no cell of $A(\theta)$ if and only if $a_1$ is odd and $a_2, \dots, a_n$
are even. Then the denominator of $\theta$ is odd, the non-returning atom has $1 - \theta$ as an end point, and it lies in
$W^c(\theta)$ if $n$ is odd and in $W(\theta)$ if $n$ is even.
\end{enumerate}
\end{theorem}

So the edge of the window falls between cells exactly on the class, there it is always an end of the non-returning atom, and
the parity of $n$ only decides on which side of it the atom falls. For instance $A(\frac13)$ is the rung $(0, \frac23)$ and the
atom $[\frac23, 1]$: $W(\frac13)$ is good and $W^c(\frac13)$ is not. At $\theta = \frac27$, $1/\theta = [3; 2]$, the atom is
$[\frac47, \frac57]$, inside the window, and $W^c(\frac27) = (\frac57, 1)$ is one cell.
For $n = 3$ take $\theta = \frac5{17}$, $1/\theta = [3; 2, 2]$. Then $A(\theta)$ is the rung $(0, \frac{10}{17})$, the cell
$(\frac{10}{17}, \frac{12}{17})$ with $\tau = 10$, the non-returning atom $[\frac{12}{17}, \frac{13}{17}]$ and the cell $(\frac{13}{17}, 1)$
with $\tau = 4$: the atom starts at the edge $\frac{12}{17}$ and lies above it, $W(\theta)$ is good, with $\frac12(3 - 1) +
\frac12 \cdot 2 = 2$ cells (Corollary~\ref{cor:count}), and $W^c(\theta)$ is not. Down the chain, the rung is emitted, $v \mapsto
v'$ carries the rest to $A(\frac57)$, and the flip to $A(\frac27)$ sends the rest of $W(\theta)$ onto $W^c(\frac27)$ and the atom
onto $[\frac47, \frac57]$, the case above. At $\theta = \frac3{10}$, $1/\theta = [3; 3]$, the second digit is odd: $A(\theta)$ is
the rung $(0, \frac35)$ and the cells $(\frac35, \frac45)$, with $\tau = 10$, and $(\frac45, 1)$, with $\tau = 4$; the edge
$\frac7{10}$ lies inside the middle cell, and, the denominator being even, every start returns. The test passes the rung,
flips to $\theta = \frac14$, $1/\theta = [4]$, and after one more rung finds the edge inside the single cell of $A(\frac12)$.
Figure~\ref{fig:chain} draws the first example down its chain.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig_chain.pdf}
\caption{The partition $A(\theta)$ at $\theta = \frac5{17}$, $1/\theta = [3; 2, 2]$, and down its chain. Grey: the rung of each
stage with $\theta < \frac12$; blue: the other cells, with their return times; hatched: the non-returning atom; ticks: the atoms.
The orange mark is the edge $1 - \theta$ of each stage. The dotted lines are the maps of Lemma~\ref{lem:ralston}: (R2) carries
$[2\theta, 1)$ onto the next bar, (D) reverses it. The bracket is the window tracked from $W(\frac5{17})$: (R2) keeps its kind and
(D) exchanges $W$ and $W^c$. At every stage the edge is an end of the atom, which lies in the other window, and $W(\frac5{17})$ is
the rung and one cell.}
\label{fig:chain}
\end{figure}

\begin{proof}
We run the test down the chain of $\theta$, with $Y := 1/\theta > 1$, for both kinds of window at once.
\begin{itemize}
\item $Y > 3$. By Lemma~\ref{lem:window}(R2) the rung lies in $W(\theta)$, and $v \mapsto v'$ carries the rest of $W(\theta)$
onto $W(\theta')$ and $W^c(\theta)$ onto $W^c(\theta')$, cells onto cells and the non-returning set onto the non-returning set
(Lemma~\ref{lem:ralston}(R2)), with $1/\theta' = Y - 2$. So $W(\theta)$ is good if and only if $W(\theta')$ is, and likewise for
$W^c$.
\item $Y = 3$. $A(\frac13)$ is the rung $(0, \frac23)$ and the image of $A(1) = A(0)$, which has no cell: from $u_0 \in (\frac12, 1]$
the walk at $\theta = 0$ steps $+1$ forever. So $W(\frac13) = [0, \frac23]$ is good and $W^c(\frac13)$ is not.
\item $2 < Y < 3$. Then $1 - \theta < 2\theta$: the edge lies inside the rung, and neither window is good.
\item $Y = 2$. From $u_0 \in (\frac12, 1]$ the walk at $\theta = \frac12$ has $u_1 \in (0, \frac12]$ and $S_2 = 0$, so $A(\frac12)$ is
the single cell $(0, 1)$, the edge $\frac12$ lies inside it, and neither window is good.
\item $1 < Y < 2$. By Lemma~\ref{lem:ralston}(D) and Lemma~\ref{lem:window}(D) the involution $v \mapsto 1 - v$ carries $A(1 -
\theta)$ onto $A(\theta)$, $W^c(1 - \theta)$ onto $W(\theta)$ and $W(1 - \theta)$ onto $W^c(\theta)$. So $W(\theta)$ is good if
and only if $W^c(1 - \theta)$ is, and $W^c(\theta)$ if and only if $W(1 - \theta)$ is: the flip exchanges the two kinds, at
$1/(1 - \theta) = Y/(Y - 1)$, i.e.\ $[1; r_1, r_2, \dots] \mapsto [r_1 + 1; r_2, \dots]$.
\end{itemize}
Let $Y = [b; r_1, \dots, r_l]$ with last digit at least $2$, and $\psi := [0; r_1, \dots, r_l]$. The steps $Y > 3$ lower $Y$ by
$2$, keeping the kind, until $Y \in (1, 3]$. If $b$ is even this ends at $2 + \psi \in [2, 3)$: neither kind is good. If $b$ is
odd and $l = 0$ it ends at $Y = 3$: $W$ is good, $W^c$ is not. If $b$ is odd and $l \ge 1$ it ends at $1 + \psi \in (1, 2)$, and
the flip passes to the other kind at $[r_1 + 1; r_2, \dots, r_l]$, again with last digit at least $2$. So, starting from a window
of either kind at $[a_1; a_2, \dots, a_n]$, the test meets the digits $a_1, a_2 + 1, \dots, a_n + 1$ with alternating kinds; it
fails at the first even one, and if all are odd it ends at the last digit, with success exactly if the kind there is $W$. From
$W(\theta)$ the kind at the $i$-th digit is $W$ for $i$ odd; from $W^c(\theta)$, for $i$ even. This is (i) and (ii). (For $n =
1$, $a_1 \ge 2$, so $a_1$ odd means $a_1 \ge 3$.)

(iii) Let $\theta = p/q$. If the edge lies in no cell, every cell, an open interval not containing the edge, lies on one side
of it; and the non-returning set, empty or a single atom $[k/q, (k + 1)/q]$ (Lemma~\ref{lem:akpar}), lies on one side of the
edge $(q - p)/q$, which is an end point of atoms. So each window is the union of the cells on its side and of its part of the
non-returning set, and a window not containing the atom is good; conversely a good window has its edge in no cell. By (i)
and (ii) this is the stated digit condition, and then exactly one of the two windows is good, since $n$ cannot be both odd
and even. The other one is not a union of cells although its edge lies in no cell, so by the above it contains the
non-returning atom; this set is therefore non-empty, $q$ is odd (Lemma~\ref{lem:akpar}), and the atom lies in the window
that is not good. Finally, on the class every step of the test carries the edge to the edge ($1 - \theta \mapsto 1 - \theta'$
under (R2), and $v \mapsto 1 - v$ exchanges the edges $1 - \theta$ and $\theta$ of $A(\theta)$ and $A(1 - \theta)$) and the
non-returning set onto the non-returning set, and the test ends at $Y = 3$, where the atom $[\frac23, 1]$ ends at the edge
$\frac23$.
\end{proof}

\subsection*{Irrational rotation numbers}
At irrational $\theta$ the same test never stops, and it identifies the start whose walk never returns. We use that the chain
reaches every cell.

\begin{lemma}\label{lem:torung}
Let $0 < \theta < 1$ and let $Z$ be a cell of $A(\theta)$. Follow $Z$ down the chain $\theta^{(0)} = \theta, \theta^{(1)},
\dots$: at each stage reduce by (P), flip by (D) when $\theta^{(k)} > \frac12$, and, while $Z$ is not the rung of that stage,
apply the map $v \mapsto v'$ of (R2). After finitely many steps $Z$ is the rung.
\end{lemma}

\begin{proof}
(P) and (D) carry cells onto cells with the same return time $\tau$ (proof of Lemma~\ref{lem:ralston}). Let $0 < \theta <
\frac12$. The start $v = 2\theta$, i.e.\ $u_0 = 1 - \theta$, has $u_1 = 1$, a cut; so a cell of $A(\theta)$ is either the rung
or contained in $(2\theta, 1)$. A cell with $\tau = 2$ is the rung: $S_2 = 0$ means $u_1 \in (0, \frac12]$, and as $u_0 + \theta
\in (\frac12 + \theta, 1 + \theta]$ with $1 + \theta < \frac32$ this forces $u_0 + \theta > 1$, i.e.\ $v < 2\theta$; so the cell
lies in the rung, and is the rung by maximality. Under (R2) a cell contained in $(2\theta, 1)$ goes to a cell of $A(\theta')$
whose return time $\tau'$ is less than $\tau$. Indeed, let $0 = t_0 < t_1 < \cdots$ be the times at which the orbit of a start of
the cell visits the set $(0, \frac12 - \theta] \cup (\frac12, 1 - \theta]$ of the proof of Lemma~\ref{lem:ralston}(R2). The
collapsed walk counted on these visits is the walk at $\theta'$, so it returns at its $\tau'$-th step, and the original walk
returns one step later: $\tau = t_{\tau' - 1} + 2 \ge \tau' + 1$. At $\theta = \frac12$ the one cell is $(0, 1)$, with $\tau = 2$,
and we call it the rung too. Since every return time is at least $2$, after at most $\tau - 2$ steps (R2) the return time is
$2$; the stage reached, after (P) and (D), lies in $(0, \frac12]$ (at $\theta^{(k)} = 0$ there is no cell), so the cell is then
the rung.
\end{proof}

\begin{theorem}\label{thm:windowirr}
Let $\theta \in (0, 1)$ be irrational and $1/\theta = [a_1; a_2, a_3, \dots]$. The walk from the start $v = 1 - \theta$ never returns to
$0$ if and only if $a_1$ is odd and $a_2, a_3, \dots$ are all even; equivalently, $1 - \theta$ lies in no cell of $A(\theta)$.
Then $1 - \theta$ is the only start meeting no cut whose walk never returns.
\end{theorem}

\begin{proof}
The walk from $v = 1 - \theta$, i.e.\ $u_0 = \frac12 + \frac\theta2$, has $u_i \in \{\frac12, 1\}$ only if $(2i + 1)\theta \in \Z$, which is
impossible; so $1 - \theta$ meets no cut. If its walk returns, at time $\tau$, then $u_0, \dots, u_{\tau - 1}$ avoid $\frac12$
and $1$, so every start close enough to $1 - \theta$ makes the same steps up to time $\tau$ and returns then, meeting no cut;
hence $1 - \theta$ is an interior point of a cell. Conversely every point of a cell returns. So $1 - \theta$ lies in a cell
exactly when its walk returns. Run the test of the proof of
Theorem~\ref{thm:window}, now with $Y = 1/\theta$ irrational, so that $Y$ never equals $2$ or $3$: the test either stops at a stage with
$2 < Y < 3$ or runs forever. Each map
of the chain carries the edge to the edge: $v \mapsto v'$ sends $1 - \theta$ to $1 - \theta'$ (proof of Lemma~\ref{lem:window}),
and $v \mapsto 1 - v$ exchanges the edges $1 - \theta$ and $\theta$ of $A(\theta)$ and $A(1 - \theta)$. While $Y > 3$ the edge lies
beyond the rung, $1 - \theta > 2\theta$. Writing $Y = [b; r_1, r_2, \dots]$ and $\psi := Y - b = [0; r_1, r_2, \dots] \in (0, 1)$, the steps $Y > 3$ end at $2 + \psi \in (2, 3)$ if $b$
is even, where the edge lies inside the rung, and at $1 + \psi \in (1, 2)$ if $b$ is odd, where the flip passes to $[r_1 + 1;
r_2, \dots]$. So the test meets the digits $a_1, a_2 + 1, a_3 + 1, \dots$ and stops at the first even one, with the edge inside
a rung of some stage; pulled back by the maps of the chain, which carry cells onto cells, the edge lies inside a cell of
$A(\theta)$. If every test digit $a_1, a_2 + 1, a_3 + 1, \dots$ is odd, no stage has $2 < Y < 3$: the chain of $\theta$ consists of the steps
$Y > 3$ and the flips, so every stage at which a rung is emitted has $Y > 3$, and there the edge lies beyond the rung. Were
$1 - \theta$ inside a cell $Z$, follow $Z$ as in Lemma~\ref{lem:torung}. By induction the image of $Z$ at each stage contains the
edge of that stage, since while it is not the rung it lies in the remainder, where $v \mapsto v'$ is applied to both. At some
stage the image of $Z$ is the rung, and then the rung contains the edge of that stage: a contradiction. So $1 - \theta$ lies in
no cell, and its walk never returns.

Uniqueness. A start that meets no cut and never returns lies in no rung of any stage (a rung is a cell), so in the remainder
at every stage. In the original coordinate the remainders are nested intervals. A run of $m \ge 1$ steps $Y > 3$ that ends at
$\tilde Y = Y - 2m \in (1, 2)$ multiplies the length of the remainder by $\tilde Y/Y = \tilde Y/(\tilde Y + 2m) < \frac12$, and the flips do not change it;
in the class case every run has $m \ge 1$, since after a flip $Y = [r_1 + 1; r_2, \dots] > 3$, and there are infinitely many
runs. So the remainders shrink to a point, which is $1 - \theta$.
\end{proof}

In Ralston's normalization ($x = u_0 - \frac12$) the non-returning starts are the strictly heavy points, and
Theorem~\ref{thm:windowirr} says that for $1/\theta$ in the digit class the strictly heavy point of \cite[Thm.~1]{Ral14} is $x =
\frac\theta2$; \cite[Ex.~7.0.2]{Ral14} is the case $\theta = \frac{\sqrt2}2$, and \cite[Ex.~2.10]{CR25} sketches, along
$1/\theta = [2m + 1; 2m + 2, 2m + 2, \dots]$, $m \ge 2$, the weaker statement that the walk from the symmetric start never
crosses $0$. Outside the class the strictly heavy point may be a start that meets a
cut, or $x = 0$, which is not a start here: at $\theta = \sqrt2 - 1$, $1/\theta = [2; 2, 2, \dots]$, it is $x = 0$
\cite[Ex.~7.0.1]{Ral14}, and indeed $\theta' \equiv \theta \pmod 1$, the map $v \mapsto v'$ expands about its fixed point $v = 1$,
and every start of $A(\theta)$ reaches the rung. We do not locate the strictly heavy point outside the class;
\cite[\S2]{Ral14} constructs it by the renormalization.

\subsection*{The even continued fraction}
The test has a second reading, in the coordinate $y = |1 - 2\theta|$, in which Ralston's rules are the even continued fraction
map \cite{KL96, BS21} and in which Dolgopyat and Sarig organize the walk \cite{DS26}. On $(\frac13, 1)$ the even continued fraction
map $y \mapsto |1/y - 2k|$, $2k$ the even integer nearest $1/y$, is $\mathcal E(y) := |1/y - 2|$; for $0 < y < \frac13$ the digit $2k$
is at least $4$, as $1/y > 3$, so the digit is $2$ exactly on $(\frac13, 1)$. Let $\mathcal O$ be the smallest set containing $\frac13$
and closed under the two branches $y \mapsto 1/(2 \pm y)$ of digit $2$, that is, the backward orbit of $\frac13$ under them; the proof
below shows that $\mathcal O$ is the set of $y$ whose even continued fraction has every digit $2$ until it reaches $\frac13$.

\begin{proposition}\label{rem:ecf}
Let $\theta = p/q \in (0, 1)$ be rational, in lowest terms, and $y := |1 - 2\theta|$. Then $W(\theta)$ is good if and only if $y \in
\mathcal O$ and $p$ is odd, and $W^c(\theta)$ is good if and only if $y \in \mathcal O$ and $p$ is even; in both cases $q$ is odd.
Equivalently \textup{(}Theorem~\ref{thm:window}\textup{)}, $1/\theta = [a_1; a_2, \dots, a_n]$ \textup{(}last digit at least
$2$\textup{)} has $n$ odd, $a_1$ odd and $a_2, \dots, a_n$ even if and only if $p$ and $q$ are odd and $y \in \mathcal O$. For each
$y \in \mathcal O$ exactly one of $\frac{1 \pm y}2$ has an odd numerator, so $\theta \mapsto |1 - 2\theta|$ maps the rationals with a
good $W(\theta)$ one-to-one onto $\mathcal O$.

Let $\theta \in (0, 1)$ be irrational. Then $1/\theta = [a_1; a_2, \dots]$ has $a_1$ odd and $a_2, a_3, \dots$ even \textup{(}the
class of Theorem~\ref{thm:windowirr}\textup{)} if and only if the iterates $\mathcal E^k(|1 - 2\theta|)$, $k \ge 0$, all lie in
$(\frac13, 1)$, that is, every digit of the even continued fraction of $|1 - 2\theta|$ is $2$.
\end{proposition}

\begin{proof}
\emph{The set $\mathcal O$.} Both maps send $[\frac13, 1)$ into itself, so $\mathcal O \subset [\frac13, 1)$; and by minimality $\mathcal O = \{\frac13\}
\cup \{1/(2 + y') : y' \in \mathcal O\} \cup \{1/(2 - y') : y' \in \mathcal O\}$, as the right-hand side contains $\frac13$ and is closed under
both maps. For $y \in (\frac13, 1)$, $y \in \mathcal O$ if and only if $\mathcal E(y) \in \mathcal O$: if $y = 1/(2 \pm y')$ with $y' \in \mathcal O$, then $y' > 0$
and $y' = \pm(1/y - 2) = \mathcal E(y)$; conversely, if $\mathcal E(y) \in \mathcal O$ then $\mathcal E(y) \ne 0$ and $y = 1/(2 \pm \mathcal E(y))$ with the sign of $1/y -
2$. For $y = r/s \in (\frac13, 1)$ the denominator of $\mathcal E(y) = |s - 2r|/r$ is less than $s$, so the $\mathcal E$-orbit of $y$ leaves $(\frac13, 1)$ after finitely many steps, at a first value in $[0, \frac13]$; applying the
equivalence above at each step, $y \in \mathcal O$ if and only if that first value is $\frac13$, which, $\mathcal E$ being the even
continued fraction map on $(\frac13, 1)$, is the reading in digits. The elements of $\mathcal O$ have odd numerator and denominator, since $1/(2 \pm r/s) = s/(2s \pm r)$ with $2s - r > 0$
and $\gcd(s, 2s \pm r) = \gcd(s, r) = 1$.

\emph{The test in $y$.} The flip $\theta \mapsto 1 - \theta$ does not change $y$, and for $\theta < \frac13$ the step (R2) sends $y =
1 - 2\theta \in (\frac13, 1)$ to $|1 - 2\theta'| = |1 - 4\theta|/(1 - 2\theta) = \mathcal E(y)$. The test of the proof of
Theorem~\ref{thm:window} flips a stage with $\theta > \frac12$ and applies (R2) at a stage with $\theta < \frac13$; so while $y >
\frac13$ it passes, after at most one flip, from $y$ to $\mathcal E(y)$, and, a flip leaving $y$ unchanged, the successive values of
$y$ along the test are $y, \mathcal E(y), \mathcal E^2(y), \dots$ for as long as they exceed $\frac13$; if some value $y_k \le \frac13$
occurs, at a stage $\theta_k$, the test ends there. If $y_k < \frac13$, then $\theta_k \in (\frac13,
\frac23)$, and after at most one flip $\frac13 < \theta \le \frac12$: the test stops, and neither window is good. If $y_k = \frac13$, then
$\theta_k = \frac13$, where $W$ is good and $W^c$ is not, or $\theta_k = \frac23$, which the flip takes to $\frac13$, so that $W^c$ is
good and $W$ is not. As in the proof of Theorem~\ref{thm:window}, each step carries a window onto a window, keeping its kind under (R2) and exchanging it
under the flip, and a window is good if and only if the window it is carried to is good; under (R2), at $\theta < \frac13$, this
uses that the rung, a cell, lies in $W(\theta)$ (Lemma~\ref{lem:window}(R2)).

\emph{Rational $\theta$.} (R2) takes $p/q$ to $p/(q - 2p)$ and the flip takes it to $(q - p)/q$, both in lowest terms; so the
denominator drops at each (R2), the test stops, and the parity of the denominator never changes. If $y \notin \mathcal O$, the iterates
$\mathcal E^k(y)$ leave $(\frac13, 1)$ before they reach $\frac13$, so $y_k < \frac13$ and neither window is good. If $y \in \mathcal O$,
then $y_k = \frac13$ and $\theta_k \in \{\frac13, \frac23\}$, so $q$ is odd, like $3$. Then the flip changes the parity of the
numerator and (R2) keeps it, while the flip exchanges the kinds and (R2) keeps them; so the window carried from $W(\theta)$ is of
kind $W$ at a stage exactly when the numerator there has the parity of $p$. At $\theta_k$ the good window is $W$ if the numerator is
odd ($\theta_k = \frac13$) and $W^c$ if it is even ($\theta_k = \frac23$). So $W(\theta)$ is good if and only if $p$ is odd, and
$W^c(\theta)$, whose kind is the other one at every stage, if and only if $p$ is even. By Theorem~\ref{thm:window}(i) this is the
digit form. Finally, the $\theta \in (0, 1)$ with $|1 - 2\theta| = y \in \mathcal O$ are the two points $\frac{1 \pm y}2$, and
both have a good window by the above. For $y = r/s$ with $r$ and $s$ odd, $\frac{1 \pm y}2 = \frac{(s \pm r)/2}{s}$, which is in
lowest terms, since a common divisor of $s$ and $(s \pm r)/2$ divides $s \pm r$ and hence $r$. The two numerators sum to the odd number
$s$, so exactly one is odd, and that point is the one with $W(\theta)$ good: $\theta \mapsto |1 - 2\theta|$ maps the rationals with a
good $W(\theta)$ one-to-one onto $\mathcal O$.

\emph{Irrational $\theta$.} Here $y$ is irrational, so no $y_k$ is $\frac13$ or $0$, and the test stops exactly when some $y_k <
\frac13$. By the proof of Theorem~\ref{thm:windowirr} it never stops if and only if $\theta$ is in the class. So $\theta$ is in the
class if and only if every $\mathcal E^k(y)$ lies in $(\frac13, 1)$.
\end{proof}

\section{The cells on the class}\label{sec:cells}
On the class of Theorem~\ref{thm:window}, $a_1$ odd and $a_2, \dots, a_n$ even, the test does more than decide: it counts the cells on
each side of the edge and lists them.

\begin{corollary}\label{cor:count}
In Theorem~\ref{thm:window}, a good $W(\theta)$ is the union of exactly $\frac12(a_1 - 1) + \frac12(a_3 + a_5 + \dots + a_n)$
cells, and a good $W^c(\theta)$ of exactly $\frac12(a_2 + a_4 + \dots + a_n)$ cells.
\end{corollary}

\begin{proof}
Count along the test of the proof of Theorem~\ref{thm:window}, writing $n_W(\theta)$, $n_{W^c}(\theta)$ for the number of cells of
$A(\theta)$ in a good $W(\theta)$, resp.\ $W^c(\theta)$. For $Y = 1/\theta > 3$ the rung lies in $W(\theta)$ and $v \mapsto v'$ carries
the rest of each window onto the window of the same kind at $\theta'$, cells onto cells, so $n_W(\theta) = n_W(\theta') + 1$ and
$n_{W^c}(\theta) = n_{W^c}(\theta')$; $n_W(\frac13) = 1$; and for $1 < Y < 2$ the flip gives $n_W(\theta) = n_{W^c}(1 - \theta)$,
$n_{W^c}(\theta) = n_W(1 - \theta)$. A digit $b$ (odd) of kind $W$ thus contributes $(b - 1)/2$: $(b - 1)/2$ rungs before the flip,
or, if it is the last digit, $(b - 3)/2$ rungs and the cell of $W(\frac13)$; a digit of kind $W^c$ contributes nothing. From
$W(\theta)$ the digits of kind $W$ are $a_1, a_3 + 1, \dots, a_n + 1$; from $W^c(\theta)$ they are $a_2 + 1, a_4 + 1, \dots, a_n + 1$.
\end{proof}

\begin{proposition}\label{rem:maxmin}
Let $\theta = p/q$ be as in Theorem~\ref{thm:window}, with $a_1$ odd and $a_2, \dots, a_n$ even. Then $W(\theta)$ contains
$\frac12(a_1 - 1) + \frac12(a_3 + a_5 + \cdots)$ cells of $A(\theta)$ and $W^c(\theta)$ contains $\frac12(a_2 + a_4 + \cdots)$, the
sums running over the digits present. Let $M$ and $m$ be the maximum and the minimum of $S_n$, $1 \le n \le q$, for the start $u_0 =
\frac12 + \varepsilon$, $\varepsilon > 0$ small, which is Ralston's start $x = 0$. Then $W(\theta)$ contains $M - 1$ cells and
$W^c(\theta)$ contains $1 - m$; that is, $M = \frac12(a_1 + 1) + \frac12(a_3 + a_5 + \cdots)$ and $m = 1 - \frac12(a_2 + a_4 +
\cdots)$.
\end{proposition}

\begin{proof}
In the class every cell lies on one side of the edge (Theorem~\ref{thm:window}(iii)), and the count in the proof of
Corollary~\ref{cor:count} applies to the cells contained in either window, good or not, since it uses only that the rung lies in
$W(\theta)$ and that $v \mapsto v'$ and $v \mapsto 1 - v$ carry cells onto cells and windows onto windows (Lemmas~\ref{lem:ralston}
and~\ref{lem:window}). This gives the two counts.

For the extremes write $L_\theta$ and $R_\theta$ and $R_\theta$ for the walks from $\frac12 + \varepsilon$ and from $1 - \varepsilon$, over $1 \le n \le q$, and
$M_L, m_L, M_R, m_R$ for their extremes. The orbit of $\frac12 + \varepsilon$ has $\frac{q + 1}2$ of its $q$ points in $(\frac12, 1]$, as
$q$ is odd, so a period of $L_\theta$ sums to $+1$. \emph{Reversal.} The flip $\jmath$ of the proof of Lemma~\ref{lem:ralston} preserves $f$
off the cuts and $\jmath(1 - \varepsilon + i\theta) = \frac12 + \varepsilon - i\theta$; so the steps of $R_\theta$ are those of $L_\theta$
in the order $l_0, l_{q-1}, \dots, l_1$, and $S_n(R_\theta) = l_0 + 1 - S_{q - n + 1}(L_\theta) = 2 - S_{q - n + 1}(L_\theta)$. Hence $M_R =
2 - m_L$ and $m_R = 2 - M_L$, and by Lemma~\ref{lem:ralston}(D) the walk $L_\theta$ is $R_{1 - \theta}$. \emph{Rung.} Let $\theta <
\frac13$, so that $q' := q - 2p > p$. In the proof of Lemma~\ref{lem:ralston}(R2) the start $\frac12 + \varepsilon$ lies in $C$ and
collapses to the start $\frac12 + \varepsilon'$ at $\theta'$, and $S_n = S'_{c(n)} + \Delta_n$ for every $n$, where $c(n)$ counts the
visits to $C$ before time $n$ and $\Delta_n \in \{0, 1\}$. Exactly $q'$ of the $q$ points of the orbit lie in $C$, since the collapse maps
them onto the orbit of the rotation by $\theta'$, so $c(n) \in [1, q']$ for $1 \le n \le q$; so $m_L(\theta') \le S_n \le M_L(\theta') + 1$. The first index $k$ at which
$S'$ attains its maximum, or its minimum, is less than $q'$, since a period of $S'$ also sums to $+1$, so $S'_{q'} = 1 = S'_1$. At the
first maximum the $k$-th step of $S'$ is $+1$, taken at a point $u \in
(\frac12, 1 - \theta]$. The point $u + \theta$ is not in $C$, or $S'$ would exceed its maximum, so it lies in $I_+$; if $u = u_t$, then
$u_{t + 2} \in (0, \theta]$, where $\Delta = 1$, and $S_{t + 2} = M_L(\theta') + 1$. Likewise, at the first minimum with $k > 1$
the $k$-th step is $-1$, at a point $u \in (0, \frac12 - \theta]$, so $u + \theta \in I_-$, and one step later $\Delta = 0$ and $S =
m_L(\theta')$; if $k = 1$, then $S_1 = 1 = m_L(\theta')$. Both times are at most $q$, as the next visit to $C$ falls within the
period. So $M_L(\theta) = M_L(\theta') + 1$ and $m_L(\theta) = m_L(\theta')$. \emph{Induction} along the chain of the proof of Theorem~\ref{thm:window},
which stays in the class ($[a_1; \dots] \mapsto [a_1 - 2; \dots]$ under (R2), $[1; a_2, \dots] \mapsto [a_2 + 1; a_3, \dots]$ under the flip),
ends at $\theta = \frac13$, and uses (R2) only at $1/\theta > 3$: there the rung adds one cell to $W$ and none to $W^c$, matching the rung step; the flip exchanges
the windows, and $M_L(\theta) - 1 = M_R(1 - \theta) - 1 = 1 - m_L(1 - \theta)$, $1 - m_L(\theta) = 1 - m_R(1 - \theta) = M_L(1 -
\theta) - 1$, matching it; and at $\theta = \frac13$ the walk is $+1, +1, -1$, with $M = 2$ and $m = 1$, while $W(\frac13)$ is one
cell and $W^c(\frac13)$ contains none.
\end{proof}

For irrational $\theta$ Ralston computes the extremes of this walk along the chain as sums of the same digits
\cite[Prop.~5.2]{Ral}; there each digit enters through $E(a)$, the largest even integer at most $a$, where the substitutions of
\cite[Table~2]{Ral} give $E(a)/2$. Here the extremes count cells.

\subsection*{The list}
The test also lists the cells. For $\theta \in \R$, not reduced, and a start $u_0$ with $\tau = \tau_\theta(u_0) < \infty$, let $\ell
= \ell_\theta(u_0)$ be the integer with $u_0 + (\tau - 1)\theta - \ell \in (0, \frac12]$, the lift of the last point. We call $(\tau, \ell)$
the \emph{displacement} of the start. It is constant on each cell, since there the last point $u_{\tau - 1}$ moves continuously and
meets no cut.

\begin{lemma}\label{lem:disp}
\begin{enumerate}
\item[(P)] $\ell_{\theta + n} = \ell_\theta + n(\tau - 1)$ for $n \in \Z$.
\item[(Rung)] If $0 < \theta < \frac12$, the starts of the rung of Lemma~\ref{lem:ralston}\textup{(R2)} have displacement $(2, 1)$.
\item[(D)] If $v$ has displacement $(\tau, \ell)$ at $\theta$, then $1 - v$ has displacement $(\tau, \tau - \ell)$ at $1 - \theta$.
\item[(R2)] Let $0 < \theta < \frac12$ and $v \in [2\theta, 1)$, and let $v'$ have displacement $(\tau', \ell')$ at the unreduced
$\theta' = \theta/(1 - 2\theta)$ \textup{(}Lemma~\ref{lem:ralston}\textup{)}. Then $v$ has displacement $(\tau' + 2\ell', \ell')$ at $\theta$.
\end{enumerate}
\end{lemma}

\begin{proof}
(P) The walk is the same, and $u_0 + (\tau - 1)(\theta + n) - (\ell + n(\tau - 1)) = u_0 + (\tau - 1)\theta - \ell$. (Rung) A start
$v < 2\theta$ has $u_0 \in (1 - \theta, 1]$ and $\tau = 2$, with last point $u_0 + \theta - 1 \in (0, \theta] \subset (0,
\frac12]$; so $\ell = 1$. (D) In $u$ the start $1 - v$ is $\jmath(u_0) = \frac32 - u_0$, and the walk from it at $1 - \theta$
visits the points $\jmath(u_i)$ and has the same $\tau$ (proof of Lemma~\ref{lem:ralston}). Its last point is
$\jmath(u_0) + (\tau - 1)(1 - \theta) - (\tau - \ell) = \frac12 - (u_0 + (\tau - 1)\theta - \ell)$, which lies in $(0, \frac12)$ off
a countable set; so its lift integer is $\tau - \ell$.
(R2) In the proof of Lemma~\ref{lem:ralston}(R2) the walk from $u_0$ returns one step after the collapsed walk, which returns
by a step $-1$ at a point $u \in (0, \frac12 - \theta]$; the last point of the walk from $u_0$ is $u + \theta \in (0,
\frac12]$, so $u_0 + (\tau - 1)\theta - \ell = u + \theta$. The collapse fixes $u$ and sends $u_0$ to $u_0 - \theta$, on a circle
of length $1 - 2\theta$; normalized, the collapsed walk is the walk at $\theta'$ from $u_0' = (u_0 - \theta)/(1 - 2\theta)$, with
last point $u/(1 - 2\theta) \in (0, \frac12]$. So $u = u_0 - \theta + (\tau' - 1)\theta - \ell'(1 - 2\theta)$, and comparing,
\[ (\tau - \tau' - 2\ell')\,\theta = \ell - \ell'. \]
If $\theta$ is irrational this gives the claim. In general, the itinerary of $u_0$ up to its return, and with it $(\tau, \ell)$,
is fixed by finitely many strict inequalities that are continuous in $(\theta, u_0)$, and the same holds for $u_0'$ at $\theta'$,
which depend continuously on $(\theta, u_0)$; so $(\tau, \ell, \tau', \ell')$ is constant for all $(\theta_1, u_1)$ near $(\theta,
u_0)$, among which are points with $\theta_1$ irrational.
\end{proof}

\begin{proposition}\label{prop:cells}
Let $\theta = p/q$ be as in Theorem~\ref{thm:window}, with $a_1$ odd and $a_2, \dots, a_n$ even. Let $P_m/Q_m$ be the convergents of
$\theta = [0; a_1, \dots, a_n]$, with $P_{-1}/Q_{-1} = 1/0$ and $P_0/Q_0 = 0/1$, and put $D_m := |Q_m\theta - P_m|$, $b_1 := a_1 - 1$
and $b_i := a_i$ for $i \ge 2$. The cells of $A(\theta)$ form blocks $i = 1, \dots, n$. Block $i$ consists of $b_i/2$ adjacent cells,
each of width $2D_{i - 1}$. The blocks with $i$ odd are stacked upward from $0$, block $i$ starting at $L_i := \sum b_m D_{m - 1}$
over the odd $m < i$; the blocks with $i$ even are stacked downward from $1$, block $i$ starting at $U_i := 1 - \sum b_m D_{m - 1}$
over the even $m < i$. The $j$-th cell of block $i$, counted from its starting point, has displacement
\[ (\tau, \ell) = (c\,Q_{i - 1} + Q_{i - 2},\ c\,P_{i - 1} + P_{i - 2}), \qquad c = \begin{cases} 2j, & i = 1, \\ 2j - 1, & i \ge 2. \end{cases} \]
What remains between the two stacks, $[L_{n + 1}, U_{n + 1}]$, is the non-returning atom.
\end{proposition}

So the cells of $W(\theta)$ are the blocks with $i$ odd and those of $W^c(\theta)$ the blocks with $i$ even, as counted in
Corollary~\ref{cor:count}, and the return times increase from the two ends of $[0, 1]$ toward the atom. In the class every $Q_m$ with $m \ge 0$ is odd,
so for $i \ge 2$, and for $i = 1$, where $\tau = c$, the condition $1 \le c < a_i$, $c \not\equiv a_i \pmod 2$, says exactly that $\tau$ is even: the fractions $\ell/\tau$ of the
cells are the intermediate fractions of $\theta$ with even denominator, each once. For irrational numbers the principal and
intermediate convergents with odd numerator and even denominator are exactly the best approximations by such fractions
\cite[Thm.~1.3(i), Prop.~3.2]{KLL24}. At $\theta = \frac5{17} = [0; 3, 2, 2]$ the blocks are $(0, \frac{10}{17})$ with $(2, 1)$, then
$(\frac{13}{17}, 1)$ with $(Q_1 + Q_0, P_1 + P_0) = (4, 1)$, then $(\frac{10}{17}, \frac{12}{17})$ with $(Q_2 + Q_1, P_2 + P_1) = (10,
3)$, and the atom $[\frac{12}{17}, \frac{13}{17}]$ remains: the partition of the example after Theorem~\ref{thm:window}.
Figure~\ref{fig:blocks} shows a case whose blocks hold more than one cell.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig_blocks.pdf}
\caption{The cells on the class at $\theta = \frac9{47}$, $1/\theta = [5; 4, 2]$, with $b_1/2, b_2/2, b_3/2 = 2, 2, 1$. Top: $A(\theta)$,
coloured by block (block 1 blue, block 2 orange, block 3 green), with the return times; blocks 1 and 3 are stacked upward from $0$,
block 2 downward from $1$, and the non-returning atom (hatched) is left between them, above the edge $1 - \theta$ (orange mark).
Middle: $[\frac{36}{47}, 1]$ enlarged. Bottom: the walk $S_n$ from $u_0 = \frac12 + \varepsilon$ over one period; its maximum $M = 4$
and minimum $m = -1$ give the $M - 1 = 3$ cells below the edge and the $1 - m = 2$ above it (Proposition~\ref{rem:maxmin}).}
\label{fig:blocks}
\end{figure}

\begin{proof}
\emph{The cells.} By Lemma~\ref{lem:ralston}, (R2) splits $A(\theta)$ into the rung and an affine copy of $A(\theta')$, (D) is a
bijection, and the chain ends at $A(1) = A(0)$, which has no cell; so every cell of $A(\theta)$ is the image of the rung of exactly
one stage of the chain. On the class the chain of the proof of Theorem~\ref{thm:window} takes the digits in blocks: block $i$ is
$b_i/2$ steps (R2) followed by a flip, except the last, which is $b_n/2 - 1$ steps (R2) ending at $\theta = \frac13$, whose rung is
its last cell; if $a_1 = 1$, block $1$ is the flip alone. Every stage that emits a rung has $\theta \le \frac13$, so its rung lies in
its own window $W$, and (R2) keeps the kind of a window while the flip exchanges it (Lemma~\ref{lem:window}).

\emph{Displacements.} (R2) is used at $\theta' < 1$, except at $\theta = \frac13$, where nothing is pulled back; so (P) is not needed.
By Lemma~\ref{lem:disp} the $j$-th rung of block $i$ has displacement $(2j, 1)$ at the start of its block, by (R2) applied $j - 1$
times, and undoing a block, (D) and then (R2) $b/2$ times with $b = b_i$, maps $(\tau, \ell)$ to $(\tau + b(\tau - \ell), \tau - \ell)$.
In $r := \tau - \ell$ this is $(\ell, r) \mapsto (r, br + \ell)$, the recurrence of the continuants $K$. From $(\ell, r) = (1, 2j - 1)$,
undoing blocks $i - 1, \dots, 1$ gives $\ell = K(b_2, \dots, b_{i - 1}, 2j - 1)$ and $r = K(b_1, \dots, b_{i - 1}, 2j - 1)$, so $\tau =
\ell + r = K(a_1, \dots, a_{i - 1}, 2j - 1)$; as $Q_m = K(a_1, \dots, a_m)$ and $P_m = K(a_2, \dots, a_m)$, this is the stated
displacement with $c = 2j - 1$. For $i = 1$ it is $(2j, 1)$.

\emph{Positions.} After $k$ steps (R2) inside block $1$ the coordinate of the stage is carried to that of $\theta$ by $v = 2k\theta +
(1 - 2k\theta)v_s$, and the rung of the stage has width $2\theta = 2D_0$ there (proof of Lemma~\ref{lem:akpar}); so the $b_1/2$
cells of block $1$ are adjacent, from $0$ upward. If $n = 1$, the rest, $[1 - \theta, 1)$, is the image of $A(1)$, the atom.
Otherwise put $s := 1 - b_1\theta$ and $\varphi := (1 - a_1\theta)/s$; then $1/\varphi = [a_2 + 1; a_3, \dots, a_n]$ is in the class,
and the rest of $A(\theta)$ is $A(\varphi)$ under $v = b_1\theta + s(1 - v_\varphi)$, which reverses orientation. The blocks of
$\varphi$ are those of $\theta$ from the second on, $b^\varphi_m = b_{m + 1}$, and $E_m := sD_m(\varphi)$ has $E_0 = 1 - a_1\theta =
D_1$, $E_1 = (a_1a_2 + 1)\theta - a_2 = D_2$ and $E_{m + 1} = E_{m - 1} - a_{m + 2}E_m$ for $m \ge 1$, the recursion of $D_{m + 2}$
(as $Q_m\theta - P_m = (-1)^m D_m$); so $sD_{m - 1}(\varphi) = D_m$. By induction on $n$, block $i$ of $\theta$ has width $2D_{i - 1}$,
the starting points $L$ and $U$ of the blocks of $\varphi$ go over to the $U_i$ and $L_i$ of $\theta$, and within a block the $j$-th
rung is emitted after the first $j - 1$. Finally, $a_iD_{i - 1} = D_{i - 2} - D_i$ gives total width $b_1\theta + \sum_{i \ge 2}
a_iD_{i - 1} = 1 - D_{n - 1} = 1 - \frac1q$ for the cells, and the gap between the stacks is the non-returning set, the atom of
Lemma~\ref{lem:akpar}.
\end{proof}

\section{Antipalindromes and the cell reflection}\label{sec:refl}
The symmetric start is a fixed point of a time reversal. The skew product $F(u, s) := (u + \theta, s + f(u))$ is reversible on the
set of points whose orbit meets no cut, which $F$ and $G(u, s) := (1 + \theta - u, s)$ preserve: there $G F G = F^{-1}$, as $f(1 - u)
= -f(u)$ off the cuts, and its orbits there that are symmetric under $G$ are those meeting $\mathrm{Fix}(G) \cup \mathrm{Fix}(F G)$
\cite[Thm.~4.2]{LR98}. When $\theta$ is irrational, or $\theta = p/q$ with $q$ even, the symmetric start gives such an orbit, through
$(u_0, 0) \in \mathrm{Fix}(G)$; for $q$ odd its orbit meets a cut, where the symmetry breaks. This section shows that every cell has a
finite counterpart of the symmetric start, at every $\theta$: its centre, whose excursion is a $G$-symmetric orbit segment
(Corollary~\ref{cor:cellrefl}). The proof goes through a statement about the walk of any arc against any other arc
(Lemma~\ref{lem:akreflect}). The generality is what the proof needs: it renormalizes the pair of arcs, and the new arcs may overlap
even when the two half-circles do not.

Lemma~\ref{lem:akreflect} is independent of Sections~\ref{sec:parity}--\ref{sec:cells}; Corollary~\ref{cor:cellrefl} uses the
displacement of Section~\ref{sec:cells}. For the lemma let $\mathbb T := \R/\Z$, $R x := x - \beta$ for a
fixed $\beta \in \R$, let $X, Y \subset \mathbb T$ be open arcs, and put $f := \mathbf 1_X - \mathbf 1_Y$ and $E := \partial X \cup \partial Y$.
For $x \in \mathbb T$ put $z_i := R^i x$ and $S_k(x) := \sum_{i < k} f(z_i)$. A point $x$ is \emph{generic} if $z_i \notin E$ for
all $i \in \Z$; for generic $x$ let $\tau(x) := \min\{k \ge 1 : S_k(x) = 0\}$.

\begin{lemma}\label{lem:akreflect}
If $\tau = \tau(x) < \infty$, then $z_i \in X$ if and only if $z_{\tau - 1 - i} \in Y$, for $0 \le i < \tau$. Hence $f(z_{\tau - 1 - i}) =
-f(z_i)$: the word of $x$ up to the first return of $S$ to $0$ is antipalindromic.
\end{lemma}
The map $\varrho(z) := z_0 + z_{\tau - 1} - z$ reflects the orbit segment $O := \{z_0, \dots, z_{\tau - 1}\}$ onto itself,
$\varrho(z_i) = z_{\tau - 1 - i}$, and the lemma says that it carries $X \cap O$ onto $Y \cap O$. When $|X| \ne |Y|$ no reflection of
the circle carries $X$ onto $Y$; only the finite set is reflected (Figure~\ref{fig:passes}, left). The arcs cannot be replaced by unions of arcs: for $\beta = \frac15$,
$X = (0, \frac15) \cup (\frac3{10}, \frac12)$, $Y = -X$ and $x = \frac7{20}$, the orbit $\frac7{20}, \frac3{20}, \frac{19}{20},
\frac34, \frac{11}{20}$ has the word $(+1, +1, -1, 0, -1)$ and $\tau = 5$. 
We know no reference for Lemma~\ref{lem:akreflect}; for palindromic return words of codings of rotations, a related
mechanism, see \cite{BMBLV11}. 

The proof lifts the orbit to a time axis, where it meets $X$ and $Y$ in one interval each per turn of the circle, a
\emph{pass}. The walk either returns within the first pass, or the numbers of integers in the passes form the walk of another
pair of arcs, over the rotation by $1/\beta$, with a shorter excursion; by induction its excursion is reflected, and this fixes
the integer times of the original one. The new arcs may overlap even when $X$ and $Y$ do not, so the induction runs over all
pairs of arcs. It uses one fact about positions.

\emph{Claim.} Let $O \subset \mathbb T$ be finite, $\varrho$ a reflection of $\mathbb T$ with $\varrho O = O$, and $A = (a, a + \ell_A)$,
$B = (b, b + \ell_B)$ arcs with $\varrho(A \cap O) = B \cap O \ne O$. Then $(z - a) + (\varrho z - b)$, with the positions taken in
$(0, \ell_A)$ and $(0, \ell_B)$, is the same real number for all $z \in A \cap O$.

\begin{proof}[Proof of the claim]
For $z, z' \in A \cap O$ let $I \subset A$ be the arc between them; $\varrho I$ is an arc of the same length between $\varrho z$ and
$\varrho z'$, both in $B$. If $\varrho I \not\subset B$, then $\varrho I \supseteq \mathbb T \setminus B$, which contains some $w \in O
\setminus B$; then $\varrho w \in I \cap O \subset A \cap O$, so $w \in \varrho(A \cap O) = B \cap O$, a contradiction. So $\varrho I
\subset B$, and since $\varrho$ reverses orientation, the position in $B$ falls by exactly what the position in $A$ gains.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:akreflect}]
By strong induction on $\tau$, for all $(\beta, X, Y, x)$ at once. If $\tau = 1$ then $f(z_0) = 0$, so $z_0 \in X$ if and only if $z_0
\in Y$. Let $\tau \ge 2$. Only $\beta \bmod 1$ matters, and for $\beta \in \Z$ we have $S_k = k f(x)$; so let $\beta \in (0, 1)$. As
$f(z_0) \ne 0$, exchanging $(X, Y, f)$ with $(Y, X, -f)$ if necessary, which leaves the statement unchanged, we may assume $z_0 \in
X \setminus Y$.

\emph{Disjoint arcs.} Let $X \cap Y = \emptyset$. Lift $X = (a, b)$ with $a < x < b$, and put $\mu := 1/\beta > 1$, $\lambda_X :=
|X| \mu$, $\lambda_Y := |Y| \mu$. The orbit $t \mapsto x - t\beta$, $t \in \R$, is in $X$ at the times $X_m := (\alpha_m, \alpha_m +
\lambda_X)$, $\alpha_m := (x - b)\mu + m\mu$, where $\alpha_0 < 0 < \alpha_0 + \lambda_X$, and in $Y$ at the times $Y_m := (\gamma_m,
\gamma_m + \lambda_Y)$, $\gamma_m := \gamma_0 + m\mu$, where $Y_m$ is the one lying between $X_m$ and $X_{m + 1}$ (Figure~\ref{fig:passes}).
No end of these intervals is an integer, as $x$ is generic, and an interval $(\alpha, \alpha + \lambda)$ with non-integer ends contains
$\lfloor \lambda \rfloor + [\{-\alpha\} < \{\lambda\}]$ integers. Let $P_0$ count the integers $t \ge 0$ in $X_0$, $P_m$ those in $X_m$ for
$m \ge 1$, and $N_m$ those in $Y_m$ for $m \ge 0$ (these lie in $t > 0$), and put $H_m := \sum_{j \le m} (P_j - N_j)$. On pass $m$ the walk
rises by $P_m$, is constant, falls by $N_m$ to $H_m$, and is constant until pass $m + 1$.

\emph{Case A: $P_0 \le N_0$.} The walk returns inside $Y_0$, with the word $(+1)^{P_0} 0^g (-1)^{P_0}$; the times in $X$ are the first
$P_0$ of $[0, \tau)$ and those in $Y$ the last $P_0$, and $t \mapsto \tau - 1 - t$ exchanges them.

\emph{Case B: $P_0 > N_0$.} Let $n_X := \lfloor \lambda_X \rfloor$ and $n_Y := \lfloor \lambda_Y \rfloor$. Then $P_0 \le n_X + 1$ and $N_0
\ge n_Y$, so $n_Y \le n_X$; if $n_Y < n_X$, then $P_m \ge N_m$ for all $m \ge 1$ and the walk stays positive for ever. So $n_X = n_Y =:
n$, $P_0 = n + 1$ is the full count of $X_0$, which therefore contains no negative integer, $N_0 = n$, and $H_0 = 1$. For $m \ge 1$,
$P_m, N_m \in \{n, n + 1\}$, so $H_m - H_{m - 1} \in \{-1, 0, 1\}$. During pass $m$ the walk is at least $\min(H_{m - 1}, H_m)$, so it
first reaches $0$ at the last integer of $Y_L$, where $L := \min\{m : H_m = 0\} \ge 1$: $\tau - 1 = \lceil \gamma_L \rceil + N_L - 1$.

\emph{Renormalization.} Put $\phi_m := \{-\alpha_m\} = \{\phi_0 - m\mu\}$, $\delta := \{\gamma_0 - \alpha_0\}$ and $\psi_m := \{-\gamma_m\} =
\{\phi_m - \delta\}$, and let $X' := (0, \{\lambda_X\})$ and $Y' := (\delta, \delta + \{\lambda_Y\})$. Then $P_m = n + p_m$ and $N_m = n +
q_m$ with $p_m = \mathbf 1_{X'}(\phi_m)$ and $q_m = \mathbf 1_{Y'}(\phi_m)$, for all $m \ge 0$; both arcs are non-empty, as $p_0 = 1$ and
$q \equiv 0$ would forbid a return. For the rotation $\phi \mapsto \phi - \mu$ and $f' := \mathbf 1_{X'} - \mathbf 1_{Y'}$, the walk from
$\phi_0$ is $S'_{k + 1}(\phi_0) = H_k$, and $\phi_0$ is generic: an end of $X'$ or $Y'$ at $\phi_m$ would put an end of $X_m$ or $Y_m$ at an
integer. So $\tau' := \tau(\phi_0) = L + 1$, and $\tau - 1 \ge \lceil \gamma_L \rceil > \gamma_L \ge (\alpha_0 + \lambda_X) + L\mu > L$ (as $N_L = P_L + 1 \ge 1$) gives $\tau' < \tau$. Let $O' :=
\{\phi_0, \dots, \phi_L\}$ and $\varrho'(\phi_k) := \phi_{L - k}$ its reflection. By induction $\varrho'(X' \cap O') = Y' \cap O'$, i.e.\ $p_k =
q_{L - k}$ for $0 \le k \le L$. By the claim for $(X', Y')$ (not all of $O'$ lies in $Y'$, else every $p_k = 1 = q_k$ and $f'(\phi_0) =
0$), $\phi_k + \psi_{L - k} =: K_1$ is constant on $\{k : p_k = 1\}$. The interiors of the complements of $X'$ and $Y'$ are arcs, and
$\varrho'$ carries the points of $O'$ in the first onto those in the second; by the claim for this pair (not all of $O'$ lies outside $Y'$,
as $q_L = p_0 = 1$), $\phi_k + \psi_{L - k} =: K_0$ is constant on $\{k : p_k = 0\}$. Both sets
are non-empty ($p_0 = 1$, $p_L = q_0 = 0$), all the values $\phi_k + \psi_{L - k}$ agree modulo $1$, $K_1 \in (0, \{\lambda_X\} +
\{\lambda_Y\})$ and $K_0 \in (\{\lambda_X\} + \{\lambda_Y\}, 2)$; so $K_0 = K_1 + 1$, and $\phi_k + \psi_{L - k} + p_k$ is one number for
all $0 \le k \le L$.

\emph{Back to the time axis.} The integers of $X_k$ are $\lceil \alpha_k \rceil = \alpha_k + \phi_k$ and the $P_k - 1$ after it, and those of
$Y_{L - k}$ are $\lceil \gamma_{L - k} \rceil = \gamma_{L - k} + \psi_{L - k}$ and the $N_{L - k} - 1$ after it. Now $P_k = n + p_k = n +
q_{L - k} = N_{L - k}$, and
\[ \lceil \alpha_k \rceil + \bigl(\lceil \gamma_{L - k} \rceil + N_{L - k} - 1\bigr) = (\alpha_0 + \gamma_L) + (\phi_k + \psi_{L - k} + p_k) +
n - 1 \]
does not depend on $k$; for $k = 0$ it is $0 + (\tau - 1)$. So $t \mapsto \tau - 1 - t$ carries the integers of $X_k$ onto those of
$Y_{L - k}$, for $0 \le k \le L$. These are all the integers of $[0, \tau)$ at which the orbit is in $X$ or $Y$: $X_0$ contains no negative
integer, $Y_{-1}$ lies before $\alpha_0 < 0$, and $X_{L + 1}$ begins after $Y_L$.

\emph{Overlapping arcs.} Let $X \cap Y \ne \emptyset$. If $Y \subseteq X$ then $f \ge 0$ and there is no return, and $X \subseteq Y$
contradicts $f(z_0) = 1$. Otherwise $\mathbb T \setminus E$ consists of four open arcs, some possibly empty, $X_1 := X \setminus \bar Y$,
$U$, $Y_1 := Y \setminus \bar X$ and $V$, in this cyclic order, with $X = X_1 \cup U$ and $Y = U \cup Y_1$ (if $X \cup Y \ne \mathbb T$), or
$X = X_1 \cup U \cup V$ and $Y = U \cup Y_1 \cup V$ (if $X \cup Y = \mathbb T$), up to $E$. On the orbit $f = \mathbf 1_{X_1} - \mathbf
1_{Y_1}$, for the disjoint arcs $X_1$, $Y_1$, whose ends lie in $E$; so by the disjoint case $\varrho$ carries $X_1 \cap O$ onto $Y_1 \cap
O$, and both are non-empty. Since $\varrho$ reverses the cyclic order of $O$ and exchanges these two blocks, it maps each of the two blocks
between them onto itself: $\varrho(U \cap O) = U \cap O$ and $\varrho(V \cap O) = V \cap O$. Hence $\varrho(X \cap O) = Y \cap O$.
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig_passes.pdf}
\caption{Lemma~\ref{lem:akreflect} at $\beta = \frac3{14}$, $X = (\frac1{20}, \frac3{10})$, $Y = (\frac9{20}, \frac34)$ and $x =
\frac{263}{960}$, with $\tau = 14$. Left: the circle, with the arcs $X$ (blue) and $Y$ (orange) of different lengths, the orbit segment
$z_0, \dots, z_{13}$ coloured by the arc it visits, the axis of $\varrho$ (dashed) and the chords $z_i z_{13 - i}$, each joining a
point of $X$ to a point of $Y$. Right: the time axis in Case~B of the proof, where $\lambda_X = \frac76$, $\lambda_Y = \frac75$ and $n = 1$.
Below: the intervals $X_m$ (blue) and $Y_m$ (orange), the numbers of integers they contain, and the integer times, coloured by the arc
they visit. Above: the walk over the excursion, with its values $H_m$ after each pass; it first reaches $0$ at the end of pass $L =
2$. Reflecting time about $\frac{\tau - 1}2$ carries the blue integers of pass $k$ onto the orange integers of pass $L - k$.}
\label{fig:passes}
\end{figure}

\begin{corollary}\label{cor:cellrefl}
For every $\theta$, the map $\Psi_\theta(v) := 2u_{\tau - 1}$, defined on the cells of $A(\theta)$, is on each cell the
reflection of that cell in its centre. In particular $\Psi_\theta$ is an involution. The centre of the cell with displacement $(\tau,
\ell)$ is $v = 1 - \ell + (\tau - 1)\theta$, the start at which $u_i + u_{\tau - 1 - i} = 1$ for $0 \le i < \tau$.
\end{corollary}

\begin{proof}
For a start $u_0$ with $\tau < \infty$ the last step is a step $-1$, so $u_{\tau - 1} = u_0 + (\tau - 1)\theta - \ell \in (0, \frac12]$
with the displacement $(\tau, \ell)$ of Section~\ref{sec:cells}, which is constant on the cell. In $v = 2(1 - u_0)$ this reads
$\Psi_\theta(v) = 2 - v + 2(\tau - 1)\theta - 2\ell$, affine of slope $-1$ on each cell with fixed point $1 - \ell + (\tau - 1)\theta$; so
it is enough to show that $\Psi_\theta$ maps each cell onto itself. The Aaronson--Keane walk is of the kind above: $u \mapsto u + \theta$
is $R$ with $\beta = -\theta$, and $f = \mathbf 1_X - \mathbf 1_Y$ with $X = (\frac12, 1)$ and $Y = (0, \frac12)$. Let $Z$ be a cell, with
return time $\tau$ and word $w$. The starts that meet no cut at times $< \tau$ and have the word $w$ form the set
$\bigcap_{i < \tau} (H_i - i\theta)$, with $H_i = X$ or $Y$ as $w_i = +1$ or $-1$; this is an intersection of open half-circles, hence
an open arc (two arcs with lengths summing to at most $1$ meet in at most one arc), and it contains $Z$, so it is $Z$. Put
$\iota(y) := -y - (\tau - 1)\theta$. For generic $y \in Z$, i.e.\ $y + i\theta \notin \{0, \frac12\}$ for all $i \in \Z$ (all but
countably many $y$), $\iota(y) + i\theta = -(y + (\tau - 1 - i)\theta)$ and $f(-u) = -f(u)$ off the cuts, so the word of $\iota(y)$ is
$w$ read backwards with the signs reversed, which is $w$ by Lemma~\ref{lem:akreflect}; hence $\iota(y) \in Z$. So the isometry
$\iota$ maps a dense subset of the open arc $Z$ into $Z$; then $\iota(Z)$ is an open arc of the length of $Z$ inside $\bar Z$, so
$\iota(Z) = Z$. Finally $\iota(u_0) \equiv
1 - u_{\tau - 1}$, the start whose coordinate is $2u_{\tau - 1} = \Psi_\theta(v)$. At the centre $\iota(u_0) = u_0$, so $u_0 + u_{\tau - 1}
\equiv 1$ and hence $u_i + u_{\tau - 1 - i} \equiv 1$, with equality for the representatives in $(0, 1)$.
\end{proof}

In the notation of the beginning of the section, the excursion from the centre of a cell is a $G$-symmetric orbit segment:
$G(u_i, S_i) = (u_{\tau - i}, S_{\tau - i})$ for $0 \le i \le \tau$, with $(u_{\tau/2}, S_{\tau/2}) \in \mathrm{Fix}(G)$. For symmetric interval exchange maps the
analogous fact, that every periodic interval is symmetric and centred at a symmetric periodic orbit, is \cite[Thm.~3.10,
Rem.~3.9]{PRK26}.

Lemma~\ref{lem:akreflect} says more than Corollary~\ref{cor:cellrefl}: the word of every cell is antipalindromic, and the same holds
for any two arcs in place of the two half-circles. The corollary alone also follows from the chain: on the
rung $\Psi_\theta(v) = 2\theta - v$; in the proof of Lemma~\ref{lem:ralston}(R2) the last point of the walk is $u + \theta$, with
$u$ that of the collapsed walk, so $\Psi_\theta(v) = 2\theta + (1 - 2\theta)\Psi_{\theta'}(v')$ for $v > 2\theta$; the flip gives
$\Psi_{1 - \theta}(1 - v) = 1 - \Psi_\theta(v)$; and every cell is carried to a rung (Lemma~\ref{lem:torung}).

\section*{Use of AI}
This paper --- its text and its proofs --- was drafted by an AI system (Claude, Anthropic) working under the author's
direction, and checked by independent AI review passes. The author takes responsibility for its content.

\end{document}